\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=23pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,microtype,array}
\usepackage{xcolor,fancyhdr}
\usepackage[hypertexnames=false,unicode]{hyperref}
\definecolor{darkink}{HTML}{142E42}
\definecolor{tealink}{HTML}{00665F}
\definecolor{slateink}{HTML}{415C70}
\definecolor{lightrule}{HTML}{A9BDBE}
\colorlet{navy}{darkink}\colorlet{ink}{darkink}
\colorlet{greenblue}{tealink}\colorlet{accent}{tealink}
\colorlet{hair}{lightrule}\colorlet{rulec}{lightrule}
\colorlet{muted}{slateink}\colorlet{soft}{slateink}
\definecolor{rust}{HTML}{983D21}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Qizheng Duan},pdftitle={Positivity and high-rank minima of the root-system R-polynomial},pdfsubject={Preprint, 3 January 2027},pdfkeywords={Root systems, box splines, unimodularity, hook lengths},colorlinks=true,urlcolor=tealink,citecolor=tealink,linkcolor=tealink,hypertexnames=false}
\newtheoremstyle{deep}{7pt}{7pt}{\itshape}{}{\color{navy}\normalfont\bfseries}{.}{.45em}{}
\theoremstyle{deep}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\inv}{\mathcal I}
\newcommand{\orb}{\mathcal O}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\mname}[1]{{\small\texttt{#1}}}
\newcommand{\barhead}[1]{\smallskip\noindent{\color{greenblue}\sffamily\bfseries#1.}\enspace}

\newcommand{\reg}{x^\circ}
\newcommand{\GF}{G_\circ}

\makeatletter
\renewcommand{\l@part}[2]{\addvspace{5pt}\noindent{\sffamily\bfseries #1}\hfill\textbf{#2}\par\nobreak}
\renewcommand{\l@section}{\@dottedtocline{1}{0.6em}{1.9em}}
\makeatother
\newcommand{\unithead}[2]{\par\addvspace{10pt}\phantomsection
\addcontentsline{toc}{part}{#1. #2}
\noindent{\sffamily\bfseries\small\color{tealink}\MakeUppercase{Part #1}}\par
\nobreak\noindent{\color{darkink}\fontsize{16}{19}\selectfont\bfseries #2}\par\nobreak\smallskip}
\newcommand{\reviewhead}{%
\thispagestyle{titlepage}%
\noindent{\sffamily\small\bfseries\color{tealink}\MakeUppercase{Algebraic combinatorics}}\hfill
{\sffamily\small\color{slateink}Working paper}\par
\vspace{3pt}\noindent{\color{tealink}\rule{\linewidth}{0.72pt}}\par\vspace{6pt}
{\raggedright\color{darkink}\fontsize{20}{23.5}\selectfont\bfseries\noindent Positivity and high-rank minima of the\\root-system $R$-polynomial\par}
\vspace{6pt}
\noindent{\sffamily\bfseries\color{darkink}Qizheng Duan}\hfill
{\sffamily\footnotesize \href{https://orcid.org/0009-0000-9292-3790}{ORCID 0009-0000-9292-3790}}\par
\vspace{1pt}
\noindent{\small School of Future Technology, University of Science and Technology of China\\
Hefei, Anhui 230026, China\enspace $\cdot$\enspace
\href{mailto:duanqizheng@mail.ustc.edu.cn}{\nolinkurl{duanqizheng@mail.ustc.edu.cn}}}\par
\vspace{7pt}\noindent{\color{lightrule}\rule{\linewidth}{0.5pt}}\par\vspace{3pt}
\begingroup\small
\noindent\textsf{\bfseries\color{tealink}Abstract.}\enspace
Let $R$ be the sum over coweight translates of the Fourier transform
of the centered box spline on the positive roots of a finite
crystallographic root system. We prove that $R$ is strictly positive
everywhere if and only if the positive roots are unimodular in the
root lattice, settling McSwiggen's Conjecture~5.7. Rank-one factors
use symmetric summation. The criterion holds for every common positive
integer multiplicity. In type $A_{n-1}$ at multiplicity one, let $G$
be the contribution from lifts of diameter less than one. We prove
that the supremum of $(G-R)/G$ is $1/(2en)+o(n^{-1})$. For all
sufficiently large $n$, the only global minimizers of $R$ are regular
$n$-gons up to the natural symmetries. We express the minimum to every
order in terms of hook lengths. The key estimate compares each orbit
of lifts with cuts of a circle and isolates the loss from one inversion.
\par\medskip\noindent\textsf{\bfseries\color{tealink}Keywords.}\enspace Root systems, box splines, unimodularity, hook lengths.\par
\smallskip\noindent\href{https://github.com/DamienHarry/root-splines/tree/v1.1.0}{\sffamily\footnotesize Verification materials\enspace $\cdot$\enspace root-splines \enspace v1.1.0}\par
\endgroup\medskip}
\renewcommand{\headrule}{\hbox to\headwidth{\color{lightrule}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{titlepage}{\fancyhead{}\renewcommand{\headrule}{}}
\begin{document}
\reviewhead
\begingroup\small
\renewcommand{\contentsname}{Contents}
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage
\unithead{I}{Strict positivity and the convolution inverse}
\section{The positivity criterion}
The Fourier transform of a centered box spline is a product of sinc
functions. When one sums the product over translates, its signs are
lost if one estimates the terms separately by their absolute values.
The problem is to control cancellation without assuming that the
residues are separated. Our reference sum consists of the nonnegative
terms obtained by cutting a circle at a gap. Part~I proves that a
fixed proportion survives. Part~II determines how much can be lost
in the worst case as the rank grows.

Let $\Phi$ be a finite crystallographic root system with a choice of positive
roots $\Phi^+$ and simple roots $\Delta$. Write $Q=\ZZ\Phi$ and
$P^\vee=\{z:\alpha(z)\in\ZZ\ \text{for every }\alpha\in\Phi\}$ in the real
dual of $\RR\Phi$. We call $\Phi^+$ \emph{unimodular} if every subfamily
spanning $\RR\Phi$ generates $Q$ over $\ZZ$. Use $\sinc(t)=\sin(t)/t$ with
$\sinc(0)=1$. For an integer $q\ge1$ set
\begin{equation}\label{eq:root}
 R^{[q]}(X)=\sum_{z\in P^\vee}
 \left[\prod_{\alpha\in\Phi^+}
 \sinc\left(\frac{\alpha(X+2\pi z)}{2}\right)\right]^q.
\end{equation}
A symmetric sum means the limit of the boxes
$|\alpha(z)|\le L$ for $\alpha\in\Delta$, as $L\to\infty$.
We use this convention whenever a rank-one component occurs at $q=1$.

\begin{thm}\label{thm:main}
If $\Phi^+$ is unimodular, \eqref{eq:root} converges to a strictly positive
value at every $X$. In this unimodular case convergence is absolute
if $q\ge2$ or there is no rank-one component. If $\Phi^+$ is not unimodular, there is an $X$ at which
every summand vanishes, for all $q$.
\end{thm}

For $q=1$ this settles the sufficiency question in
\cite[Conjecture 5.7, p.~455]{McS}, first posed in 2019 as
\cite[Conjecture 5.1.5]{pre}. Necessity is \cite[Proposition 5.6]{McS}.
The sign in \eqref{eq:root} is essential. For odd $q$ there are negative
summands even in type $A$. The nonnegative character coefficients of
Etingof and Rains \cite[Theorem 1.1]{ER} do not by themselves imply the
pointwise bound, since an irreducible character can take negative values.

\barhead{Why strict positivity matters}
The multiplier $R=R^{[1]}$ mediates between an orbital volume function
and tensor product multiplicities. Coquereaux and Zuber \cite{CZ} and
Coquereaux \cite{Coq} give explicit formulas in small ranks.
Theorem~\ref{thm:main} removes the zero-set obstruction to taking Fourier
coefficients of $1/R$ in \cite[(51)]{McS}, uniformly across arguments of
each unimodular system. Section~\ref{sec:inverse} gives a quantitative
inverse. The root-system hypothesis matters. Kravatskiy's
ten-column list \cite{counter} has a vanishing symbol. A
\href{https://github.com/DamienHarry/root-splines/blob/v1.1.0/papers/cardinal-thresholds.pdf}{companion paper}
studies sharp thresholds for general unimodular lists. Neither proof
depends on the other.

\subsection{The circle formulation}
Measure angles in turns and put $S(u)=\sinc(\pi u)$. With
$x=(x_1,\ldots,x_n)\in\RR^n$ and $b\in\ZZ^n$ define
\begin{equation}\label{eq:circle}
 F_b(x)=\prod_{i<j} S(x_j-b_j-x_i+b_i),\qquad
 R_n^{[q]}(x)=\sum_{b\in\ZZ^n/\ZZ\ind} F_b(x)^q.
\end{equation}
The quotient can always be read as $b_1=0$. We abbreviate $R_n^{[1]}=R_n$.
Order the residues of $x$ so that $0\le x_1\le\cdots\le x_n<1$.
The cut after $r$ has labels $b_i=\ind_{i>r}$, for $1\le r\le n$.
Write $F_r^\circ$ for its product and
$G_q=\sum_{r=1}^n(F_r^\circ)^q$, $G=G_1$.
Every cut has nonnegative product. The cut after $n$ has positive product.

\begin{thm}\label{thm:circle}
For $n\ge3$ the series in \eqref{eq:circle} converges absolutely and
$R_n^{[q]}(x)>0$. The following bounds hold after ordering the residues,
including coincident points.
\begin{equation}\label{eq:mainlower}
 R_n\ \ge\ \frac{G}{160}\quad(n\ge5),\qquad
 R_n^{[q]}\ \ge\ \frac{G_q}{24}\quad(n\ge3,\ q\ge3).
\end{equation}
For $n=2$ the symmetric sum at $q=1$ is 1 and the sums for $q\ge2$ are
absolutely convergent and strictly positive.
\end{thm}

The factor $1/160$ is a relative bound. The scale of $G$ itself can be
very small in high rank. Theorems~\ref{thm:min} and \ref{thm:uniform} in Part~II locate the
minimum for sufficiently large $n$ and quantify the loss as $n\to\infty$.

\subsection{From arbitrary root systems to circles}\label{sec:roots}
We give a reduction which avoids the classification theorem. Use simple
roots as lattice coordinates. If a positive root $v$ has $v_i\ge2$,
replacing simple root $i$ by $v$ gives a real basis of index $v_i$.
Set $\alpha_j(X)/(2\pi)=\ind_{j=i}/v_i$. For each shift $z$, if
$\alpha_j(z)\ne0$ for some $j\ne i$, the corresponding simple factor
vanishes. Otherwise the argument of $S$ for $v$ is $1+v_i\alpha_i(z)$,
a nonzero integer. This gives the asserted common zero.

Suppose then that all coordinates of positive roots belong to $\{0,1\}$.
Draw an edge between two simple roots when their Cartan entry is nonzero.
Off-diagonal entries are nonpositive integers, with symmetric vanishing.
Each edge has both entries equal to $-1$, by reflecting one simple root
in the other. A simple path has a positive root supported exactly on
its vertices, with coefficient one on each. Indeed, extend the path one
vertex at a time by reflection at the new vertex. Its new coefficient
is the number of its neighbors already on the path. This must equal one.
In particular no path can have a chord.

Take a longest path in a connected component. If an outside vertex is
adjacent to two of its vertices, reflection of the whole path root
gives a coefficient at least two. If adjacent to just one, it cannot
be adjacent to an endpoint by maximality. For an interior vertex,
reflect first in the outside vertex and then in the vertex of attachment.
The latter coefficient becomes $-1+3=2$, again impossible. Connectivity
therefore makes the component a path.

All nonempty intervals on this path are roots. Conversely, a nonempty
run of ones in any positive root can be shortened at the left end by
reflection until only one of its vertices remains. If another run were
present anywhere, reflecting in this singleton would give a root with
both signs. Thus the positive roots are precisely the intervals in
separate paths. Each such list is unimodular. To see this, send simple
coordinates in a path of length $n-1$ to the consecutive differences
$e_{i+1}-e_i$ of vertex vectors. Intervals map to all $e_j-e_i$, $i<j$.
Every real spanning subfamily gives a connected graph and paths in that
graph express all the differences integrally.

Finally, choose $x_{i+1}-x_i=\alpha_i(X)/(2\pi)$ in each path.
Coweight shifts give arbitrary integral changes of these differences,
which are exactly $b_i-b_{i+1}$ modulo a common translation of $b$.
The symmetric boxes factor over paths. On paths of rank at least two
the boxes exhaust an absolutely convergent series by
Theorem~\ref{thm:circle}. Single vertices use the symmetric prescription.
The empty system has value 1. This proves Theorem~\ref{thm:main}
subject to Theorem~\ref{thm:circle}.

\section{A comparison by cuts}\label{sec:cut}
We first take distinct residues, in increasing order. Regard the positions
and the labels as doubly infinite strings with
$x_{i+n}=x_i+1$ and $b_{i+n}=b_i+1$. Their difference is periodic.
A directed inversion is an element of
\[
 \inv(b)=\{(i,j):1\le i\le n,\ i<j<i+n,\ b_i>b_j\}.
\]
For any such arc put $d_{ij}=x_j-x_i$ and $h_{ij}=b_i-b_j$.
An unordered pair gives at most one inversion. Its absolute lifted
distance is $d_{ij}+h_{ij}$ in that case and is below one otherwise.
In particular, with $T=\sum_{\inv(b)}h_{ij}$,
\[
 \operatorname{sgn}F_b=(-1)^T,\qquad
 w(b)=\prod_{(i,j)\in\inv(b)}(1+h_{ij})^{-1}.
\]

\begin{lem}[Comparison by cuts]\label{lem:comparison}
There is a probability vector $(p_r)_{r=1}^n$ depending only on $b$,
unchanged by adding a constant and equivariant under cyclic reindexing,
such that
\begin{equation}\label{eq:mix}
 |F_b|\ \le\ \prod_r(F_r^\circ)^{p_r}
  \prod_{(i,j)\in\inv(b)}\frac{d_{ij}}{d_{ij}+h_{ij}}
 \ \le\ w(b)\sum_r p_r F_r^\circ .
\end{equation}
\end{lem}

The essential point is that all placements of the points use the same
probabilities. For a given placement, a bound by the largest cut alone
would cost a factor of $n$ when summed over rotations.

\subsection{Fitting a pivot string}
For each pivot $s$ modulo $n$ take the binary string
\[
 u_i^{(s)}=\ind_{b_i>b_s},\qquad s\le i<s+n .
\]
Starting with singleton blocks, merge adjacent blocks when the left
mean exceeds the right mean. Use the first such pair in the linear
order if a choice arises. At termination put $c_i^{(s)}$ equal to its
block mean. This is the pool-adjacent-violators construction. The
initial zero remains zero. Extend by $c_{i+n}^{(s)}=c_i^{(s)}+1$ to
obtain a nondecreasing sequence. Define
\begin{equation}\label{eq:potential}
 p_r=\frac1n\sum_{s=1}^n(c_{r+1}^{(s)}-c_r^{(s)}),\qquad
 C_{ij}=\sum_{r=i}^{j-1}p_r\quad(i<j<i+n).
\end{equation}
Then $p$ is a probability vector with the required invariances, and
$C_{ij}$ is the probability of a cut on the forward arc.

\begin{figure}[ht]
\centering
\includegraphics[width=0.96\linewidth]{fit.pdf}
\caption{One pivot. The jumps of the fitted means give the probabilities
of the three cuts after positions 1, 7 and 10 for this pivot. Averaging
over pivots gives \eqref{eq:potential}.}\label{fig:fit}
\end{figure}

Every raw prefix of a final block has mean at least the block mean,
and every suffix has mean at most that mean. To check this inductively,
a prefix of a merged block either lies in the higher block or adds a
prefix of the lower block. In the latter case replacing the added prefix
by its block mean and then extending it to the full block can only
lower the resulting mean. Use equality of the total sums for suffixes.
Thus fitting decreases the sum over any prefix of the string weakly
and increases the sum over any suffix weakly.

For any subinterval $K$ of one fitted string, suppress the superscript.
We claim
\begin{equation}\label{eq:linear}
 \sum_{i<j\in K}(c_j-c_i)
 \le \#\{i<j\text{ in }K:u_i<u_j\}.
\end{equation}
Pairs in the same block contribute zero on the left. If $A,B$ are
the intersections with $K$ of two distinct blocks in that order, the
first is a suffix and the second a prefix, possibly whole blocks.
Hence $\bar u_A\le c_A\le c_B\le\bar u_B$. The contribution is at most
$|A||B|(\bar u_B-\bar u_A)$, the number of increasing binary pairs
minus the number of decreasing pairs across the blocks. Summing proves
\eqref{eq:linear}.

\subsection{A window inequality}\label{sec:windows}
\begin{lem}\label{lem:windows}
For any consecutive window $J$ of at most $n$ indices in the extended strings,
\begin{equation}\label{eq:windows}
 \sum_{i<j\in J}C_{ij}\le P(J),\qquad
 P(J)=\#\{i<j\text{ in }J:b_i<b_j\}.
\end{equation}
\end{lem}

\begin{proof}
Number the $m$ positions locally from 1 to $m$. A pivot outside $J$,
modulo $n$, has all of $J$ inside one fitted copy. Its unaveraged sum
is at most $P(J)$ by \eqref{eq:linear}, since an increasing binary pair
comes from an increasing pair of labels.

Take an inside pivot $s$, placing its fitted value at zero. On the left,
the raw values in the preceding copy are $-\ind_{b_i<b_s}$ since the
labels are integral. On the right, in the current copy, they are
$\ind_{b_j>b_s}$. The pairs crossing or touching the pivot contribute
$(m-s+1)\sum_{i<s}(-c_i)+s\sum_{j>s}c_j$. By the suffix and prefix
bounds, this is at most
\[
 (m-s+1)\#\{i<s:b_i<b_s\}
     +s\#\{j>s:b_s<b_j\}.
\]
Summed over these pivots, it charges $m+1-(j-i)$ to each increasing
pair $i<j$.

For the other pairs apply \eqref{eq:linear} separately to each side.
A triple $i<k<j$ admits only two possible charges. Pivot $j$ can charge
$(i,k)$ on the left only if $b_i<b_j\le b_k$. Pivot $i$ can charge
$(k,j)$ on the right only if $b_k\le b_i<b_j$. Both require $b_i<b_j$
and they exclude one another. Charge the triple to its outer pair.
This costs at most $j-i-1$ more per increasing pair. The total for
the $m$ inside pivots is therefore at most $mP(J)$. Adding the outside
pivots and dividing by $n$ proves the claim.
\end{proof}

\subsection{Controlling the changes of distance by a convex kernel}
For $0<d<1$ write $H(d)=\max(0,\log((1-d)/d))$. Twice differentiating
on $(0,1/2)$ and accounting for the jump in the derivative gives
\[
 H(d)=4(1/2-d)_+
 +\int_0^{1/2}(t-d)_+
     \left(\frac1{t^2}-\frac1{(1-t)^2}\right)\,dt .
\]
The density is nonnegative. For a fixed $0<t\le1/2$, integrate
\eqref{eq:windows} over the starts of circular windows of length $t$.
An oriented pair of separation $d$ is included in forward order for a set
of starts of length $(t-d)_+$. These windows have at most $n$ points.
Taking the indicated nonnegative combination yields
\begin{equation}\label{eq:surplus}
 \mathcal S(b,x)=\sum_{i=1}^n\sum_{j=i+1}^{i+n-1}
 H(d_{ij})\left(\ind_{b_i<b_j}-C_{ij}\right)\ge0.
\end{equation}
Here $d_{ij}=x_j-x_i$ for all forward arcs. No singular integral at zero
arises for distinct points. Equivalently one can interpolate $H$ at the
finitely many distances and use a finite sum of nonnegative tents.

\begin{proof}[Proof of Lemma~\ref{lem:comparison}]
Orient each unordered pair so that $d=d_{ij}\le1/2$ and set $a=b_j-b_i$.
The expected log distance for a random cut is $\log d+C_{ij}H(d)$.
The actual log distance is
\[
 \log|d-a|=\log d+\ind_{a>0}H(d)+
 \begin{cases}
  \log((d-a)/d),&a<0,\\
  0,&a=0,1,\\
  \log((a-d)/(1-d)),&a>1.
 \end{cases}
\]
In the last line the inversion uses the reverse arc of length $1-d$
and height $a-1$. The absolute sine numerators are identical for all
lifts, since labels are integral. Thus
\begin{equation}\label{eq:identity}
 \log\frac{\prod_r(F_r^\circ)^{p_r}}{|F_b|}
  =\mathcal S(b,x)+\sum_{(i,j)\in\inv(b)}
       \log\frac{d_{ij}+h_{ij}}{d_{ij}}.
\end{equation}
This proves the first inequality. Use weighted AM--GM and
$d/(d+h)\le1/(1+h)$ for the second.
\end{proof}

\section{The count over all lifts}\label{sec:count}
Rotate a label string using its extension. Each rotation advances
$\sum_{i=1}^n b_i$ by one modulo $n$, so an orbit $\orb$ modulo
common translation has exactly $n$ elements. Sign and weight are
constant on it. For $q\ge1$, taking the $q$th power of
\eqref{eq:mix}, using the geometric mean of the $q$th powers, then
summing over the rotations gives
\begin{equation}\label{eq:orbit}
 \sum_{b\in\orb}|F_b|^q\le w(\orb)^q G_q .
\end{equation}
Indeed, each cut receives total coefficient one by equivariance of $p$.

Each orbit has one representative of the form
\begin{equation}\label{eq:canon}
 b_1=0,\qquad b_2,\ldots,b_n\ge1 .
\end{equation}
Start just at the last occurrence of the minimum label in one period
and normalize the first label to zero. The earlier part of the old
period rises by one, proving existence. Conversely, all later positions
in the old period must be strictly higher and all earlier ones weakly
higher. This proves uniqueness.
Set
\[
 h(i,j)=|b_j-b_i|-\ind_{b_j>b_i}\quad (i<j),\qquad
 A=\max_{i<j}h(i,j)=\max_i b_i-1.
\]
Each $h(i,j)$ is either zero or the inversion height for that pair.
Write $T=\sum_{i<j}h(i,j)$, $w=\prod_{i<j}(1+h(i,j))^{-1}$, and over
\eqref{eq:canon} form
\[
 Z_n=\sum_b w,\qquad O_n=\sum_{b:\,T\ {\rm odd}}w.
\]

\begin{prop}\label{prop:budget}
We have $Z_3\le6$, $Z_4\le10$ and
\[
   Z_n\le5,\qquad O_n\le33/20\qquad(n\ge5).
\]
\end{prop}

\subsection{Deleting the two extremes}
Fix $A=a\ge1$, put $m=n-2$ and let $r$ be the first index with $b_r=a+1$.
Delete indices $1,r$, keeping the other $m$ in order. The pair $1,r$
contributes $1/(a+1)$. For each remaining letter the product of its
two factors involving deleted letters is
\begin{equation}\label{eq:delete}
 \begin{cases}
 [b_i(a+1-b_i)]^{-1}\le1/a,
       &1<i<r,\quad 1\le b_i\le a,\\
 [b_i(a+2-b_i)]^{-1}\le1/(a+1),
       &r<i\le n,\quad 1\le b_i\le a+1 .
 \end{cases}
\end{equation}
Among the remaining letters the weights are unchanged. Modulo common
translation their unrestricted sum is $m Z_m$, counting all rotations.
For each such class there are at most $a+1$ allowed translations. This
cancels the factor of the deleted pair. Thus for $m\ge3$ the tail with
$A\ge K$ in either sum is bounded by
\begin{align}
 &mZ_m\sum_{a\ge K}\sum_{s=0}^m a^{-s}(a+1)^{s-m}
   = mZ_m\sum_{a\ge K}
       \left(\frac{a+1}{a^m}-\frac{a}{(a+1)^m}\right)\notag\\
 &\qquad = mZ_m\left(\frac{K+1}{K^m}+2\sum_{a>K}a^{-m}\right)
   \le \frac{mZ_m}{K^m}\left(K+1+\frac{2K}{m-1}\right).
 \label{eq:tail}
\end{align}
Here $s=r-2$ and the last step is the integral test.

\subsection{Initial bounds}
Write $H_a=\sum_{j=1}^a 1/j$ for the harmonic numbers, distinct from
the kernel $H(d)$. Summing the first line of \eqref{eq:delete} over
allowed letters gives $2H_a/(a+1)$ by partial fractions. The second
gives $2H_{a+1}/(a+2)\le2H_a/(a+1)$. Dropping the interaction among
the remaining letters thus gives
\[
 Z_{m+2}\le1+(m+1)\sum_{a\ge1}\frac1{a+1}
   \left(\frac{2H_a}{a+1}\right)^m .
\]
For $m=1$ set $Q_a=(H_a+1)/(a+1/2)$. Then
\[
 Q_a-Q_{a+1}
 =\frac{H_a+1/(2(a+1))}{(a+1/2)(a+3/2)}
 \ge\frac{H_a}{(a+1)^2}.
\]
Separating $a=1$ gives $Z_3\le1+4(1/4+Q_2)=6$.
For $m=2$ use $H_a^2\le a+1$. This holds through $a=4$ directly,
and adding $1/(a+1)$ preserves the square-root bound for $a\ge4$
since $\sqrt{a+1}+\sqrt{a+2}\le a+1$. Consequently
\[
 Z_4\le1+12\sum_{a\ge1}(a+1)^{-2}
 \le 1+12\sum_{a\ge1}\left(\frac1{a+1/2}-\frac1{a+3/2}\right)=9 .
\]
We use the weaker budget 10 for uniformity with the formal proof.

\subsection{A two-letter recurrence}\label{sec:binary}
Write $Z_n^{<K},O_n^{<K}$ for the sums restricted to $A<K$.
For $K=2$ the tail of the anchored word has letters 1 and 2.
Every 2 contributes one height from the anchor and one for each 1
to its right. Thus $w=2^{-T}$. To count by parity, let $M_j(r,p)$
be the mass for $j$ letters with $r$ extra ones to their right, counting
their effect on the cost and taking parity $p\in\{0,1\}$. Deleting
the last letter gives
\[
 M_{j+1}(r,p)=M_j(r+1,p)+2^{-r-1}M_j(r,(p+r+1)\bmod2),
 \qquad M_0(r,p)=\ind_{p=0}.
\]
The following table specifies $10^5 U(r,p)$ for $0\le r\le6$.
\begin{center}
\small
\begin{tabular}{crrrrrrr}
\toprule
$r$ &0&1&2&3&4&5&6\\
\midrule
$p=0$ &215690&149035&111776&109388&102551&102400&100800\\
$p=1$ &133309&25464&19098&5126&4805&1600&1575\\
\bottomrule
\end{tabular}
\end{center}
For $r\ge7$ use $U(r,p)=\ind_{p=0}+(128/127)2^{-r}$. In both cases
\[
 U(r,p)\ge U(r+1,p)+2^{-r-1}U(r,(p+r+1)\bmod2),
 \qquad U(r,p)\ge\ind_{p=0}.
\]
For the tail this uses $U(r,p)\le128/127$ and for the first seven
levels it is direct substitution. Induction on $j$ gives $M_j\le U$,
hence
\begin{equation}\label{eq:binary}
 Z_n^{<2}\le7/2,\qquad O_n^{<2}\le4/3.
\end{equation}
A useful interpretation records, at each 2 from left to right, one
plus the number of ones to its right. These are the parts of a
partition of $T$ in decreasing order allowing ties. For fixed $n$
this encoding is injective.

\subsection{Six finite rows}
Here are all integer data needed for the remaining cases. Take
$Q_0=10^{12}$ and replace each $w=1/D$ by the upper bound
$\lceil Q_0/D\rceil/Q_0$. The two long columns are the integer
numerators of these upper bounds, summed over all words and over odd
words, respectively. The last column uses \eqref{eq:tail} with the
inductive budgets $6,10,5,5,\ldots$.
\begin{center}
\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{rrr r r r}
\toprule
$n$&$K$&Words&All&Odd&Bound on tail\\
\midrule
5&21&194481&3933765258957&1555385346838&$86/1029$\\
6&8&32768&3708728883022&1438451547873&$215/1536$\\
7&5&15625&3593179890176&1385567790584&$17/250$\\
8&4&16384&3533022610667&1352228877831&$99/2048$\\
9&3&6561&3495850328683&1335616932432&$175/2187$\\
10&3&19683&3482439008913&1327652888285&$1360/45927$\\
\bottomrule
\end{tabular}
\end{center}
The entire procedure for a row is the following integer loop.
\begin{small}
\begin{verbatim}
all = odd = 0
for b in {0} x {1,...,K}^(n-1):
    D = 1
    T = 0
    for i < j:
        h = abs(b[j]-b[i]) - int(b[j] > b[i])
        D = D*(1+h)
        T = T+h
    a = 1 + (10^12-1) div D
    all = all+a
    odd = odd+a*(T mod 2)
\end{verbatim}
\end{small}
There are $285\,502$ words in total. The formal proof uses the Lean
kernel to reduce a prefix recursion and proves that this equals the
desired count. A second check uses a recurrence on multisets with
exact fractions, and a third obtains heights from the actual positions
of a regular polygon lifted on an integer grid. The scripts
\mname{exact/boxes.py} and \mname{audit/Counting/independent\_counts.py}
provide these cross-checks.

\begin{proof}[Completion of Proposition~\ref{prop:budget}]
Adding each tail to each scaled column gives the desired bounds through
$n=10$. For $n\ge11$ put $K=2$, $m=n-2\ge9$. The omitted tail is at most
\[
 5m\,2^{-m}\left(3+\frac4{m-1}\right)\le315/1024.
\]
Adding this to $7/2$ and $4/3$ in \eqref{eq:binary} gives values
below $5$ and $33/20$, respectively. This closes the induction.
\end{proof}

\section{Recovering strict positivity}\label{sec:recover}
\subsection{Three exceptional orbits}\label{sec:blocks}
The odd budget $33/20$ exceeds one. We improve only three terms.
For $u,v\ge1$ and $B=u+v<n$, use a cyclic window with label string
\[
      (1^u,0^v,1^{n-B}).
\]
Superscripts here denote repetitions. There are $uv$ inversions,
all between the first two blocks and of height one.
Compare with the two ordinary cuts obtained by replacing the first
$B$ letters by all ones or all zeros, using exponents $u/B$ and $v/B$
respectively in their geometric mean. For $i\le u<j\le B$, the factor in
the ratio of the actual magnitude to this mean is $d_{ij}/(1+d_{ij})$.
The remaining change comes from external letters. Put
$L(t)=\log(t/(1-t))$. Each $k>B$ contributes to the log of the
geometric mean divided by the actual magnitude
\[
 \frac1B\sum_{i\le u<j\le B}
    \big[L(x_k-x_i)-L(x_k-x_j)\big]
 \ \ge\ \frac4B\sum_{i\le u<j\le B}d_{ij},
\]
since $L'(t)=1/[t(1-t)]\ge4$. Weighted AM--GM and rotation therefore
bound the orbit magnitude divided by $G$ by
\begin{equation}\label{eq:block}
 \left(\sup_{0<d<1}\frac{d}{1+d}
       \exp\left(-\frac{4(n-B)}B d\right)\right)^{uv}.
\end{equation}
For $n\ge5$, the choice $(1,1)$ costs at most
$1/(2e(n-2))\le1/16$, using $e>8/3$. For $(1,3)$ and $(3,1)$ the
single-factor bound is at most $d e^{-d}/(1+d)\le d/(1+d)^2\le1/4$.
The two orbit bounds are thus each $1/64$.

The representatives in \eqref{eq:canon} are $(0,1^{n-2},2)$,
$(0,1^{n-4},2,1,1)$ and $(0,1^{n-4},2,2,2)$. They are distinct and
have odd weights $1/2$, $1/8$, $1/8$. Retaining the positive cut orbit
and applying the comparison to the remaining negative orbits yields
\begin{equation}\label{eq:sumcost}
 R_n\ge\left(1-\frac{33}{20}+\frac12+\frac28-\frac1{16}-\frac2{64}\right)G
      =G/160 .
\end{equation}

\subsection{Repeated roots, convergence and ties}
For $q=2$ all terms are nonnegative and an ordinary cut gives strict
positivity. For $q\ge3$ we only have to bound orbits of odd $T$.
Indeed, each even-$T$ summand is nonnegative at every power. Since
\[
  w^{-1}=\prod_{i<j}(1+h(i,j))\ge 1+T,
\]
odd words with $A<2$ have $w\le1/2$, and those with $A\ge2$ have
$T\ge3$ and $w\le1/4$. By \eqref{eq:orbit} and \eqref{eq:binary},
\[
 \sum_{T\ {\rm odd}} w^q
   \le\tfrac14 O_n^{<2}+\tfrac1{16}Z_n
   \le\tfrac13+\tfrac{10}{16}=\tfrac{23}{24}\qquad (n\ge3).
\]
The cut orbit supplies $G_q$, proving the second bound of
\eqref{eq:mainlower}. The same comparisons yield $G_q/160$ for
$n\ge5$ if $F_b^q$ is replaced by $\operatorname{sgn}(F_b)|F_b|^q$
for any real $q\ge1$. In fact one raises each of the three special
bounds as well as the general one to that power before summing.

For a fixed representative $b$, \eqref{eq:mix} implies
$|F_b|^q\le w(b)$, as $|S|\le1$. This bound extends by continuity to
the closed ordered region $x_1\le\cdots\le x_n\le x_1+1$. The sum of
the majorants for $n\ge3$ is $n Z_n<\infty$, giving uniform absolute
convergence there and justifying the preceding groupings. A compact
set meets only finitely many translated order regions after reduction
modulo one, so the original series is locally uniformly convergent.
All lower bounds extend to ties. A cut between equal residues has a
unit difference and hence contributes zero. Cutting in a positive
gap gives diameter less than one, and at least one such gap exists.
Conversely, fixing the smallest lifted position of a lift of diameter
less than one forces each residue to use its unique representative in
the half-open unit interval starting there. Thus $G$ is exactly the
sum of the contributions of all lifts of diameter less than one.

\subsection{Small ranks}
For two vertices, $q=1$, we need $\sum_{j\in\ZZ}S(t+j)=1$ with
symmetric summation. These are the Fourier coefficients, up to
reflection of the index, of $u\mapsto e^{2\pi i t u}$ on $[-1/2,1/2]$.
The symmetric Fourier sums converge at zero to its value 1 by the
Dirichlet theorem. If $q\ge2$, absolute convergence follows by comparison
with a $p$-series. Reduce $t$ to $[0,1)$. At $t=0$ the sum is 1.
Otherwise the terms with indices $m,-1-m$, $m\ge0$, have the same
sign $(-1)^{mq}$ and strictly decreasing magnitudes on each side.
Grouping consecutive even and odd $m$ gives a positive sum.

It remains to treat $q=1$ at $n=3,4$. Set $x_n=0$. Before periodization,
$F_0$ is the Fourier transform, in the convention $e^{2\pi i t}$, of
the law on the first $n-1$ coordinates of
\[
 Y=\sum_{i<j}U_{ij}(e_j-e_i),\qquad
 U_{ij}\ \text{independent and uniform on }[-1/2,1/2].
\]
The last coordinate is determined by zero sum. Integrating the absolutely
periodized bound over a fundamental cube shows $F_0\in L^1$.
Fourier inversion gives a continuous nonnegative density supported in
the image of the cube of $U$'s. The Fourier coefficients of $R_n$ are
its samples at the integral vectors $m$ of sum zero, by integrating the
series against a character and unfolding. A nonzero sample must satisfy
\begin{equation}\label{eq:facet}
 \left|\sum_{i\in I}m_i\right|<\frac{|I|(n-|I|)}2
 \qquad(\emptyset\ne I\subsetneq\{1,\ldots,n\}).
\end{equation}
Only edges crossing the cut $I$ contribute, and a continuous density
vanishes on each supporting hyperplane.

For $n=3$ the singleton inequalities force $m=0$. Thus $R_3=R_3(0)=1$.
For $n=4$ the entries belong to $\{-1,0,1\}$ and the two-element
inequalities exclude two positive or two negative entries. Symmetry
and nonnegativity of the coefficients imply
\[
 R_4(x)=a+b\left|\sum_{j=1}^4 e^{2\pi i x_j}\right|^2,\qquad b\ge0 .
\]
At $(0,0,1/2,1/2)$ only lifts equal within each coincident pair survive.
Thus $a=\sum_{k\in\ZZ} S(k+1/2)^4>0$. In fact $a=1/3$ by twice
differentiating $\sum_{k\in\ZZ}(k+t)^{-2}=\pi^2\csc^2(\pi t)$ at
$t=1/2$, and $R_4(0)=1$ gives $b=1/24$, in agreement with
\cite[(64)]{CZ}. This finishes Theorem~\ref{thm:circle}.

\section{An exponentially decaying convolution inverse}\label{sec:inverse}
Use Lebesgue measure giving the root lattice $Q$ covolume one, and denote
by $b_Q$ the density of the centered box spline of the positive roots.
For unimodular $\Phi^+$, the preceding Fourier argument on each path
and the direct rank-one calculation give
\[
 R(X)=\sum_{\tau\in Q} b_Q(\tau)e^{i\tau(X)}.
\]
The sum is finite. A rank-one interval has no jump at an integer
sample. Under a Euclidean measure giving $Q$ covolume $V$ the same
formula uses $b_Q=Vb_{\rm E}$. These conventions matter for inversion.

\begin{cor}\label{cor:inverse}
On a unimodular system let $\delta=\min R>0$ and
$M=\max\{\norm{\tau}:b_Q(\tau)\ne0\}$ for any norm on lattice
coordinates. Let $c(\tau)$ be the Fourier coefficient of $1/R$ with
probability Haar measure on the dual torus of $Q$. Then
$c*(b_Q|_Q)=\delta_0$, and if $M>0$,
\begin{equation}\label{eq:decay}
 |c(\tau)|\le\delta^{-1}(1-\delta)^{\lceil\norm{\tau}/M\rceil}.
\end{equation}
Consequently the sample convolution has a bounded inverse on
$\ell^p(Q)$ for $1\le p\le\infty$.
\end{cor}

\begin{proof}
Nonnegative samples and $R(0)=1$ give $R\le1$. Expand
$1/R=\sum_{j\ge0}(1-R)^j$ uniformly. The $j$th term has frequencies
of norm at most $jM$ and each coefficient is bounded by
$(1-\delta)^j$. Summing the tail proves \eqref{eq:decay}, hence
$c\in\ell^1(Q)$. Multiplying the Fourier series proves the inverse
identity. If $M=0$, then $R=1$ and $c=\delta_0$.
\end{proof}

An explicit, conservative bound for $n\ge5$ follows by cutting in a
largest gap, of length at least $1/n$, and using monotonicity of $S$
on $[0,1]$. It gives
\[
 \min R_n\ge\frac1{160}
 \left(\frac{\sin(\pi/n)}{\pi(1-1/n)}\right)^{\binom n2}.
\]
This also explains the utility of the sharper high-rank estimates in
Part~II.

For completeness, let $P$ be the weight lattice and $Q^\vee$ the
coroot lattice. On $\mathfrak t/(2\pi Q^\vee)$, coefficients of $1/R$
outside $Q$ vanish by $2\pi P^\vee$ periodicity. The coefficients in
$Q$ agree with those on $\mathfrak t/(2\pi P^\vee)$ under probability
Haar measure. In particular the integral in \cite[(51)]{McS} is
absolutely convergent. Extend $c$ by zero to $P$, write
$\eta'=\eta+\rho$ and put $D=\lambda+\mu+Q$. With Weyl group $W$,
dominant chamber $\mathcal C_+$ and dominant integral $\lambda,\mu$,
the sampled identity \cite[Corollary 5.1, (40)--(42)]{McS} reads
\[
 \sum_{\tau\in D}\mathcal J_Q(\lambda',\mu',\tau')\delta_{\tau'}
 =\left(\sum_{\gamma\in Q} b_Q(\gamma)\delta_\gamma\right)*
 \left(\sum_{\tau\in D\cap\mathcal C_+} C^\tau_{\lambda\mu}
          \sum_{w\in W}\det(w)\delta_{w\tau'}\right).
\]
The left side uses the full coset, with the signed volume outside the
dominant chamber. When there are rank-one factors all density arguments
on the right are lattice points, away from rank-one jumps. Convolving
with $c$ and reading the coefficient at $\nu'$ gives
\[
 C^\nu_{\lambda\mu}=
 \sum_{\tau\in\lambda+\mu+Q}
 \mathcal J_Q(\lambda',\mu',\tau')\,c(\nu-\tau)
\]
for dominant integral $\nu$. Indeed, the signed Weyl orbits in
that identity leave just the coefficient at the strictly dominant
$\nu'$ after inversion. Here $\mathcal J_Q=V\mathcal J_{\rm E}$
if the volume identity is originally written with $b_{\rm E}$.
This application uses the existing volume identity. The contribution
of strict positivity is to justify an inverse independent of the
weights, with the decay in \eqref{eq:decay}.

\section{Verification and scope}\label{sec:verification}
The \href{https://github.com/DamienHarry/root-splines/blob/v1.1.0/VERIFY.md}{verification guide}
specifies Lean 4.36.0 and Mathlib revision \mname{fc4f59e5}.
Start with \mname{Lean/Check.lean} and the declarations below.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Assertion&Lean declaration\\
\midrule
Spans and symmetric limit&\mname{Public.McSwiggen}\\
Literal dual lattice and sine quotient&\mname{ProbeAudit.checkPublic}\\
Converse and sufficiency&\mname{BasedR.criterion}\\
Unconditional sum without rank one&\mname{BasedR.coweight\_sum}\\
Common multiplicity $q\ge2$&\mname{BasedR.copies\_criterion}\\
Comparison and odd budget&\mname{CircleR.wt\_mix}, \mname{CircleR.odd\_mass}\\
First bound in \eqref{eq:mainlower}&\mname{CircleR.ordered\_quantitative}\\
Second bound in \eqref{eq:mainlower} given $G_q>0$ &\mname{CircleR.copies\_large}\\
\bottomrule
\end{tabular}
\end{center}
The formal proof uses discrete second differences for the convex
kernel. For three and four points it uses partial fractions and
trigonometric interpolation in place of the short Fourier support
argument given here. All six finite rows are checked by natural-number
reduction inside the kernel. The formal statements exclude any
assumption of summability in the main theorem. The real-exponent
remark, the inverse estimates and the applications to representation
theory lie outside these formal statements. Part~II is a separate
analytic proof. Its finite checks concern the hook expansion only.

\par\bigskip
\unithead{II}{Cuts, cancellation and the minimum in high rank}
\section{The minimum and the first correction}
We now specialize to type $A_{n-1}$ at multiplicity one. Two estimates
are needed. A uniform expansion bounds the effect of all lifts that are
not cuts. A local curvature estimate detects the minimum even when two
configurations have almost the same cut sum. For clarity, we collect
the notation used in both estimates.

For $x_1\le\cdots\le x_n<x_1+1$, set $x_{i+n}=x_i+1$ and
$g_i=x_{i+1}-x_i$. With $S(u)=\sin(\pi u)/(\pi u)$ and $S(0)=1$, let
\[
 F_b=\prod_{i<j} S(x_j-b_j-x_i+b_i),\qquad
 R=\sum_{b\in\ZZ^n/\ZZ\ind}F_b,\qquad
 B=\sum_{b\in\ZZ^n/\ZZ\ind}|F_b|.
\]
We take $n\ge3$. The cut $C_i$ is the contribution $F_b$ when
$b_j=\ind_{j>i}$ for one period. Write $G=\sum_i C_i>0$,
$\reg_i=i/n$, and
\[
 \GF=G(\reg)=n\, n^{n/2}\prod_{j=1}^{n-1}
          \left(\frac{n}{2\pi j}\right)^{n-j}.
\]
The last expression uses the absolute Vandermonde determinant
$n^{n/2}$ at the $n$th roots of unity. Up to zero contributions,
$G$ is the sum of lifts of diameter less than one.

\begin{thm}\label{thm:min}
For all sufficiently large $n$, the global minimizers of $R$ are
the regular $n$-gons, up to permutation, rotation and integer translations.
For any fixed positive integer $K$,
\begin{equation}\label{eq:hookexp}
 \frac{\min R}{\GF}=
 \sum_{|\lambda|<K}(-1)^{|\lambda|}
 \prod_{c\in\lambda}\frac{h(c)^2}{n^2-h(c)^2}
 +O_K(n^{-2K}),
\end{equation}
where the sum is over partitions, including the empty partition,
and $h(c)$ is the hook length of a cell. In particular the normalized
minimum starts with
\[
 1-n^{-2}+7n^{-4}-42n^{-6}+484n^{-8}+O(n^{-10}).
\]
\end{thm}
We give no numerical threshold for this theorem. In particular it leaves
open which intermediate ranks have the same uniqueness property.

\begin{thm}\label{thm:uniform}
Let $E$ be the absolute mass of the one-inversion orbit defined below.
Uniformly over all positions, as $n\to\infty$,
\begin{equation}\label{eq:exp}
 R=G-E+O(G/n^2),\qquad B=G+E+O(G/n^2).
\end{equation}
Both remainders can be of order $G/n^2$. Moreover
\[
 \lim_{n\to\infty} n\sup_x\frac{E}{G}
 =\lim_{n\to\infty} n\sup_x\frac{G-R}{G}
 =\lim_{n\to\infty} n\sup_x\frac{B-G}{G}=\frac1{2e}.
\]
\end{thm}

\barhead{Inputs from Part I}
Extend $b_{i+n}=b_i+1$. The directed inversions have $1\le i\le n$,
$i<j<i+n$ and $b_i>b_j$. Their heights are $h_{ij}=b_i-b_j$,
their distances $d_{ij}=x_j-x_i$. Put
\[
 A=\max h_{ij},\qquad T=\sum h_{ij},\qquad
 w=\prod(1+h_{ij})^{-1}
\]
over the inversions, with $A=0$ in their absence. For distinct
residues the sign is $(-1)^T$. Rotating the extended labels gives
orbits of size $n$ modulo translation. The cuts are the only $A=0$ orbit.
The orbit estimate in Part~I bounds the absolute mass of each orbit by
$wG$. Its deletion estimate at $K=2$ bounds the mass of all $A\ge2$
by $O(n2^{-n})G$.

We record the finer identity behind that estimate. For each pivot $s$,
fit the binary values $\ind_{b_i>b_s}$ on $s\le i<s+n$ by repeatedly
merging adjacent blocks of decreasing means and assigning block means.
Extend the resulting $c^{(s)}$ by adding one each period. Average the
jumps at edge $r$ over all $s$ to obtain probabilities $p_r$. For
a forward arc $(i,j)$ put $P_{ij}=\sum_{r=i}^{j-1}p_r$.
For distinct residues, with $H(d)=(\log((1-d)/d))_+$,
\begin{align}
 |F_b| &= \prod_r C_r^{p_r} e^{-\mathcal S}
        \prod_{\inv(b)}\frac{d_{ij}}{d_{ij}+h_{ij}},\label{ii:eq:identity}\\
 \mathcal S&=\sum_{i=1}^n\sum_{j=i+1}^{i+n-1}
 H(d_{ij})\big(\ind_{b_i<b_j}-P_{ij}\big)\ge0 .\notag
\end{align}
Here $\inv(b)$ denotes the inversion set. The surplus is a nonnegative
combination of window inequalities, which we now strengthen. The
probabilities rotate with the labels and are independent of positions.
Thus any bound on the last two factors of \eqref{ii:eq:identity} uniform
under rotation gives that same bound for the orbit mass divided by $G$.

\section{The first correction and a uniform remainder}\label{sec:uniform}
Every $A=1$ orbit has a representative
\begin{equation}\label{ii:eq:block}
 \underbrace{b_1,\ldots,b_L}_{D},
 \underbrace{1,\ldots,1}_{J},\qquad
 b_1=1,\quad b_L=0,\quad b_i\in\{0,1\},\qquad N=|J|=n-L.
\end{equation}
In the canonical representative $(0,1^a,2,\ldots)$ from Part~I
rotate to the first 2 and subtract one. The old anchor becomes the
last zero. All inversions are within $D$ and have height one.
The first and last letters account for $L-1$ distinct inversions or
more, so $L\le T+1$. Each successive 1 in $D$ records the number
of zeros to its right, giving an injective encoding by a partition
of $T$. With $p(T)$ the number of partitions,
$\sum_T p(T) (T+1)^j 2^{-T}<\infty$ for every fixed $j$ by the
partition product. In particular $L>n/2$ costs exponentially little,
using $\sum_T p(T)2^{-T/2}<\infty$.

\subsection{A strengthened window inequality}
Fit the binary block $D$ by itself to obtain $c_i$. Define
$e_i=\sum_{j=1}^i(b_j-c_j)$ for $1\le i\le L$ and $e_0=0$.
Every $e_i\ge0$ by the prefix property. At a descent $b_i=1,b_{i+1}=0$,
\[
 e_i\ge\max(1-c_i,c_{i+1})\ge1/2.
\]
A pivot $s\in J$ fits exactly this block, up to translation. Its raw
string consists of initial zeros, the bits in $D$, and final ones.
The constant segments leave the fit on $D$ unchanged.

For a consecutive window $W$ of at most $n$ positions put
$a=|W\cap J|$ modulo $n$. Define
\[
 d_W=\sum_{i<L}e_i
  \left(\ind_{W\text{ ends at }i}+\ind_{W\text{ starts at }i+1}\right)
\]
using the actual two ends of the linear window, taken modulo $n$.
We claim
\begin{equation}\label{eq:extra}
 \sum_{i<j\in W}\big(\ind_{b_i<b_j}-P_{ij}\big)
 \ \ge\ \frac{Na}{2n}d_W .
\end{equation}

For an end at $i<L$, take each pivot in $W\cap J$. In the
inside-pivot proof of Part~I, the raw prefix sum on its right exceeds
the fitted sum by $e_i$. This difference is multiplied by the pivot's
local position in $W$. The $a$ positions are distinct, so at least
$a(a+1)e_i/2$ is saved before averaging. If $0<a<N$, the window
starts within $J$ and ends in the prefix of $D$. For each of the $N-a$
exterior pivots outside $W$, the cross pairs from these $a$ equal
letters to the prefix save exactly $a e_i$ in comparison with the
number of increasing pairs. The internal contribution has nonnegative
slack by the linear block inequality of Part~I. This saves in total at
least $[a(a+1)/2+a(N-a)]e_i$. For a starting boundary use the suffix
calculation with the roles reversed. When both boundaries contribute
and $a>0$, the entire exterior lies in $W$, and the two savings use
the two separate sides of each inside pivot. All other pair charges
are unchanged. Division by $n$ proves \eqref{eq:extra}.

\begin{lem}\label{lem:extra}
The surplus in \eqref{ii:eq:identity} satisfies
\[
 \mathcal S\ge\frac{2N^2}{n}\sum_{i<L}e_i g_i.
\]
\end{lem}
\begin{proof}
Use the tent representation
$H(d)=4(1/2-d)_++\int_0^{1/2}(t-d)_+(t^{-2}-(1-t)^{-2})\,dt$.
The factor $a$ in \eqref{eq:extra} sums over exterior indices in the
window. Fix $k\in J$ and the boundary $i,i+1$ in $D$. Put
$d=x_k-x_{i+1}$ and $d'=1-x_k+x_i$. Integrating over window starts,
the weight of windows containing $k$ and starting at $i+1$ is
$H(d)-H(d+g_i)$. Indeed for each length $t$ the starts have measure
$(t-d)_+-(t-d-g_i)_+$. The last-index condition gives
$H(d')-H(d'+g_i)$. Since $d+d'+g_i=1$, their sum is
\[
 \log\frac{(1-d)(d+g_i)}{d(1-d-g_i)}\ \ge\ 4g_i
\]
by the derivative of $\log(t/(1-t))$. Now sum over $k$ and $i$.
\end{proof}

\subsection{Bounding the remainder}
We may assume $L\le n/2$. If there are at least two descents, apply
Lemma~\ref{lem:extra} at two of them. Each corresponding inversion
factor is bounded, after including its share of the surplus, by
$\sup_{d>0}d e^{-nd/4}=4/(en)$. The other factors cost at most $1/2$
each. If there is just one descent then $D=1^u0^v$ with $u+v=L$.
The fit is constant, and direct summation gives
\[
 \sum_{i<L}e_i g_i=
 \frac1L\sum_{i\le u<j\le L}(x_j-x_i).
\]
For $T=uv\ge2$ use two of those pairs. Their individual costs are
bounded by $2L/(en)$. In both cases the orbit mass divided by $G$ is
at most $C n^{-2}(T+1)^2 2^{-T}$ with an absolute $C$. Summing over
partitions proves the claimed $O(n^{-2})$ relative bound.

The unique $T=1$ orbit has $D=10$. Let $U_i$ be the magnitude of the
term with this pair at $i,i+1$, so that $E=\sum_i U_i$.
For distinct residues the comparison in Section~\ref{sec:recover} is exact before
the derivative bound. With $L(t)=\log(t/(1-t))$ write
\begin{align}
 D_i &= \sum_{j=2}^{n-1}
     \left[L(x_{i+j}-x_i)-L(x_{i+j}-x_{i+1})\right],\notag\\
 U_i &= \sqrt{C_{i-1} C_{i+1}}\,
      \frac{g_i}{1+g_i}\,e^{-D_i/2}.\label{eq:one}
\end{align}
The letter $L$ in a function argument denotes the logarithm above.
Since $D_i\ge4(n-2)g_i$,
\begin{equation}\label{eq:first}
 E/G\le 1/(2e(n-2)).
\end{equation}
All estimates of masses extend to ties by absolute uniform convergence.
This proves \eqref{eq:exp} and the upper bounds of Theorem~\ref{thm:uniform}.

\section{Sharpness without a separation assumption}
\subsection{Many nearly equal cuts}
Fix $m\ge1$ and send $n$ to infinity. Put $n-2m$ points at 0 and the
remaining points in pairs at
\[
 \tfrac12+y_a\pm g/2,\qquad g=\tfrac1{2n},\qquad
 2ny_a=(2a-m-1)(\log n-\log\log n)+\log\frac{(m-a)!}{(a-1)!}
\]
for $1\le a\le m$. Number the points starting at the first pair,
so that $C_0$ denotes the cut after the cluster.
Write $\varepsilon_n=(1+\log\log n)/\log n$. For fixed $m$,
$y_a=O_m(\log n/n)$ and
$y_b-y_a=(b-a)(\log n/n)(1+O_m(\varepsilon_n))$ for $a\ne b$,
so the pairs are separated for large $n$.

For a singleton $i$ the log ratio $V_i=\log(C_i/C_{i-1})$ equals
$\sum_{j=1}^{n-1}L(x_{i+j}-x_i)$ by moving this point across the cut.
For $i=2a-1$, the within-pair terms cancel in $V_i+V_{i+1}$.
The cluster contributes $-8ny_a+O_m(1/\log n)$ using
$L(1/2-t)=-4t+O(t^3)$. Each other pair has four distances given
by $|y_b-y_a|$ up to errors at most $g$, or their complements.
It follows that
\[
 V_i+V_{i+1}=
 -8ny_a+4\sum_{b\ne a}\operatorname{sgn}(b-a)\log|y_b-y_a|
 +O_m(1/\log n)=O_m(\varepsilon_n).
\]
In the last step the signed sum of $\log|b-a|$ gives the factorial
ratio in the definition of $y_a$. Also $D_i=2+O_m(1/\log n)$.
Indeed, the cluster contributes
$(n-2m)g(4+O_m((\log n/n)^2))$ and each other singleton contributes
$O_m(gn/\log n)$. The identity
$V_i-V_{i+1}=2L(g)+D_i$ now gives
\[
 C_{2a}=C_0(1+O_m(\varepsilon_n)),\qquad
 C_{2a-1}=O_m(C_0/n),\qquad
 G=C_0(m+1+O_m(\varepsilon_n)).
\]
Cuts internal to the cluster vanish. For the chosen singleton pairs all
external logarithms in $D_i$ are finite, so the formula extends by
continuity. Each of the $m$ selected terms
in \eqref{eq:one} equals $C_0(1+O_m(\varepsilon_n))/(2en)$.
Keeping just these terms gives
\[
 \liminf_{n\to\infty} n\sup_x E/G\ \ge\ \frac{m}{2e(m+1)}.
\]
Let $m\to\infty$ and use \eqref{eq:first}. This order of limits
requires no uniformity in $m$.

\subsection{The second-order remainder is necessary}
Take three points $0,g,2g$ with $g=1/(2n)$ and put the remaining
$n-3$ at $1/2+g$. Both outer cuts at the three points have the same
contribution $C$. The two inner cuts each give
\[
 C\,\frac{g}{1-g}\frac{2g}{1-2g}
       \left(\frac{1+2g}{1-2g}\right)^{n-3}=O(C/n^2).
\]
In \eqref{ii:eq:block} with $L\le n/2$, both boundaries of $D$ have
a unit jump in the extended labels. Neither can split the cluster for
a nonzero term. As $n-3>L$ for large $n$, the whole block must lie
among the three singletons. After excluding $T=1$, only $100$ and
$110$ remain, each with positive contribution
\[
 C\,\frac{g}{1+g}\frac{2g}{1+2g}
       \left(\frac{1-2g}{1+2g}\right)^{n-3}.
\]
All excluded tails are exponentially small relative to $G$.
Since $G\sim2C$, for these configurations both $n^2(R-G+E)/G$ and
$n^2(B-G-E)/G$ tend to $1/(2e^2)$. This proves
Theorem~\ref{thm:uniform}. The example is a lower bound on the size
of the second-order error. We do not assert its optimality.

\section{A quantitative minimum for the cut sum}\label{sec:G}
Translate the points so that
$x_i=i/n+\eta_i/n$ with $\sum_i\eta_i=0$. Write
$U=\|\eta\|_2$, $M=\|\eta\|_\infty$.
\begin{prop}\label{prop:G}
For $n\ge7$,
\[
  \log(G/\GF)\ge \frac{n-20/3}{n^2}U^2 .
\]
In particular the regular polygon is the unique minimum of $G$
up to the stated symmetries.
\end{prop}
\begin{proof}
A uniform point of the circle cuts at edge $i$ with probability $g_i$.
Applying the weighted geometric mean inequality to $C_i/g_i$ gives
\begin{equation}\label{eq:entropy}
 \log G\ \ge\ \sum_{i<j}\ell(x_j-x_i)-\sum_i g_i\log g_i,\qquad
 \ell(t)=\log\frac{\sin(\pi t)}{\pi}-(1-t)\log t-t\log(1-t).
\end{equation}
An arc of length $t$ switches the lifted distance to $1-t$ with
probability $t$, which explains the pair contribution. Equality holds
at $\reg$. Use continuity to include zero gaps.

Write $A_0(t)=\sum_{j\ge1}((j+t)^{-2}+(j+1-t)^{-2})$. By the partial
fraction expansion of the squared cosecant,
$\ell''=1/t+1/(1-t)-A_0(t)$. The symmetric convex $A_0$ has maximum
$\pi^2/3-1$ at the endpoints. Thus $(\ell-t\log t)''\ge2-\pi^2/3>-4/3$.
We also have $\ell''\ge2$. Indeed, $A_0$ is convex as a function of
$z=(t-1/2)^2$ by expanding both summands of each pair in powers of
$t-1/2$ and retaining the even powers, all with positive coefficients.
Its chord bound is
\[
 A_0(t)\le A_0(1/2)+4z(A_0(0)-A_0(1/2))\le\pi^2-8+4z ,
\]
whereas $1/t+1/(1-t)\ge4+16z$.

Group the unordered pairs by shortest cyclic index span $j$.
Each class contains the $n$ arcs of that span, weighted by $1/2$
when $2j=n$. The lengths have mean $j/n$ and $\ell(t)=\ell(1-t)$.
Use the lower second derivative bounds against that mean, incorporating
the entropy term into the span-one class. If $\mathcal D$ denotes the
excess of the right hand side of \eqref{eq:entropy} over its value
at $\reg$, we obtain
\[
 \log(G/\GF)\ge\mathcal D\ge\frac1{n^2}\left(
 \sum_{i<j}(\eta_i-\eta_j)^2-\frac53\sum_i(\eta_{i+1}-\eta_i)^2\right).
\]
The first sum is $nU^2$ and the second is at most $4U^2$.
\end{proof}

\section{Localization and curvature of the signed sum}
Suppose $R(x)\le R(\reg)$. All estimates below are uniform over such $x$.
The expansion \eqref{eq:exp} and \eqref{eq:first} give
$\log(G/\GF)=O(n^{-1})$. Proposition~\ref{prop:G} implies $U=O(1)$.

\subsection{Improving the localization}
First suppose the residues are distinct and set $a_i=ng_i$.
In \eqref{eq:one}, use
$L'(t)=1/t+1/(1-t)$. Because
$x_{i+j}-x_i\le(j+2M)/n$ and
$1-x_{i+j}+x_{i+1}\le(n-j+1+2M)/n$, we have
\[
 D_i\ge2a_i\sum_{j=2}^{n-1}\frac1{j+2M}\ge2a_i\log n-O(1).
\]
Here $M\le U=O(1)$ and $0\le a_i\le1+2M$. Thus
\begin{equation}\label{eq:small}
 U_i\le C\sqrt{C_{i-1}C_{i+1}}\, a_i n^{-1-a_i}.
\end{equation}
The bound extends by continuity to all ties, without having to evaluate
$D_i$ at an endpoint. The maximum of
$a n^{-a}$ over $a\ge0$ is $1/(e\log n)$. Hence $E/G=O(1/(n\log n))$.
Apply \eqref{eq:exp} to $x$ and $\reg$ again to obtain
$U=O(1/\sqrt{\log n})$. In particular $M\le1/8$ for large $n$ and
$a_i\ge1-2M\ge3/4$. A second application of \eqref{eq:small}
gives $E/G=O(n^{-7/4})$, hence $U=O(n^{-3/8})$. Now
$M\log n=o(1)$, so the estimate improves once more to $E/G=O(n^{-2})$
and $U=O(n^{-1/2})$. This last estimate on $E/G$ holds along the
whole segment $x(t)=\reg+t\eta/n$, $0\le t\le1$.

\subsection{Individual derivatives}
For each lift put $f_b(t)=\log|F_b(x(t))|$. The residues on the segment
are distinct. For $d=x_j(t)-x_i(t)$ and $q=b_j-b_i$,
\begin{equation}\label{eq:curv}
 0\le-f_b''(t)=
 \sum_{i<j}\left(\pi^2\csc^2(\pi d)-\frac1{(d-q)^2}\right)
  \frac{(\eta_j-\eta_i)^2}{n^2}\le C U^2 .
\end{equation}
Indeed the bracket is nonnegative by $|\sin\pi(d-q)|\le\pi|d-q|$
and is at most $C n^2/\min(j-i,n-j+i)^2$.
At zero the derivative of the common log sine numerator vanishes
by symmetry. Summing the reciprocal distances gives
\[
 |f_b'(0)|\le C\log n\sum_i|\eta_i|
       \le C\sqrt n\log n\,U .
\]
With \eqref{eq:curv} this bounds the derivatives on the segment.
For each fixed $n$ these bounds and the summable majorant of Part~I
justify twice differentiating the original sum term by term.

For cuts write $f_r^\circ=\log C_r$. Listing the positions starting
at $r+1$ gives
\begin{equation}\label{eq:deriv}
 (f_r^\circ)'(0)=\sum_{j=1}^n c_j\eta_{r+j},\qquad
 c_j=H_{n-j}-H_{j-1},\qquad H_j=\sum_{a=1}^j a^{-1}.
\end{equation}
Since $|c_j|\le1+\log(n/j)$ on the first half and the second half
is its negative reflection, $\sum c_j^2=O(n)$. Thus the cut log derivatives
are $O(\sqrt n\,U)$. The same holds for one-inversion terms, each
differing from a cut at a single index. At zero the derivative difference
is bounded by $C\log n\,U$ from the pairs touching that index.
All these bounds hold throughout by \eqref{eq:curv}. As $\sqrt n\,U=O(1)$,
each $C_r$ is between $c\GF/n$ and $C\GF/n$ with absolute positive constants.

\subsection{Fourier lower bound on the cut derivatives}
Set $A(z)=\sum_{j=1}^n c_jz^{j-1}$. For $z^n=1$, $z\ne1$, taking
first differences gives
\[
 (1-z)A(z)=2\sum_{j=1}^{n-1}\frac{1-\Re z^j}{j}\ge2.
\]
For $|1-z|\le1/\log n$ this suffices to show
$|A(z)|\ge c\log n$. Otherwise
$\sum_{j=1}^{n-1}z^j/j=O(1+\log\log n)$ by splitting at
$\lceil\log n\rceil$ and using summation by parts on the tail,
whose partial geometric sums are at most $2/|1-z|$ in magnitude.
We again get $|A(z)|\ge c\log n$.
Parseval applied to \eqref{eq:deriv} and $\sum\eta_i=0$ now give
\[
 \sum_r((f_r^\circ)'(0))^2\ge c\log^2 n\,U^2.
\]
By \eqref{eq:curv} the Euclidean norm of the perturbation of the derivative
vector is $O(\sqrt n\,U^2)=O(U)$, so the same bound with a smaller $c$
holds throughout.

The negative log curvature is much smaller on average. Orient each
pair along a span $j\le n/2$ and put $d=(j+O(M))/n$. Exactly $j$ of
the $n$ cuts cross that arc. The bracket in \eqref{eq:curv}, averaged
over the cuts, becomes
\[
 \pi^2\csc^2(\pi d)-\frac{1-j/n}{d^2}-\frac{j/n}{(1-d)^2}=O(n/j),
\]
since $\pi^2\csc^2(\pi d)-d^{-2}$ is bounded on $(0,2/3]$.
Summing over the spans gives
$\sum_r (-(f_r^\circ)'')/n\le C(\log n) U^2/n$.
Using the comparability of cut weights to $G/n$ for the two signs,
we conclude
\begin{equation}\label{eq:Gcurv}
 G''/G\ge(c\log^2 n-C\log n)U^2/n.
\end{equation}

\subsection{The other lifts}
Positive noncuts can lose at most $CU^2$ times their magnitude in the
second derivative. Negative terms lose at most $(f_b')^2$ times their
magnitude. The mass of the one-inversion terms is $O(G/n^2)$ on our
segment. Positive noncuts have mass $O(G/n^2)$ by the absolute remainder
estimate in Section~\ref{sec:uniform}. The remaining negative terms
have mass $O(G/n^3)$. Indeed $A\ge2$ costs exponentially little.
For $A=1$ the remaining negative terms have $T\ge3$. All inversion
arcs lie in a block of length at most $T+1$, so each corresponding
factor in \eqref{ii:eq:identity} is at most $(T+2)/n$. Take this estimate
for three inversions and use $1/2$ on all the others. The partition
bound now gives the assertion.

For $U>0$ the following are thus upper bounds on possible negative
contributions to $R''/(GU^2)$.
\begin{center}\small
\begin{tabular}{@{}lcc@{}}
\toprule
Terms & Absolute mass divided by $G$ & Potential loss\\
\midrule
Positive noncuts&$O(n^{-2})$&$O(n^{-2})$\\
One inversion&$O(n^{-2})$&$O(n^{-1})$\\
Other negative terms&$O(n^{-3})$&$O(n^{-2}\log^2 n)$\\
\bottomrule
\end{tabular}
\end{center}
All are $o(\log^2 n/n)$. Thus $R''(t)>0$ throughout the segment for
sufficiently large $n$. The directional derivative at $\reg$ is a
linear functional invariant under cyclic shifts of $\eta$ by translation
and permutation symmetry. Its value on the average of the shifts is zero.
Hence $R'(0)=0$ and $R(x)>R(\reg)$, a contradiction. We have proved
the asserted uniqueness for sufficiently large $n$.

\section{The value at the regular polygon}
\subsection{Hooks of the defect partition}
For a binary word $b$ put $I=\{(i,j):i<j,\ b_i=1,\ b_j=0\}$.
At $\reg$ there is an exact formula
\begin{equation}\label{eq:hook}
 \frac{|F_b(\reg)|}{\GF/n}
   =\prod_{(i,j)\in I}\frac{(j-i)^2}{n^2-(j-i)^2}.
\end{equation}
Comparison with the all-ones cut gives $s/(n+s)$ on each $10$
pair and $s/(n-s)$ on each $01$ pair, with $s=j-i$. For every
zero position $i$, the product of $r/(n-r)$ over the positive residues
$r=k-i\bmod n$, $k\ne i$, equals one. Multiply over the zero
positions. Zero--zero pairs cancel, proving that the product of
$s/(n-s)$ over the $01$ pairs equals the same product over the $10$
pairs. This gives \eqref{eq:hook}. At $\reg$ all rotations in the orbit
have the same contribution, so its absolute mass divided by $\GF$
is also \eqref{eq:hook}.

Each 1 in $D$ gives a row of the partition in Section~\ref{sec:uniform}.
List the zeros to its right from right to left in this row. The cell
of $(i,j)\in I$ has as many cells to its right as there are intervening
zeros, and as many below as there are intervening ones. Its hook length
is therefore $j-i$. Conversely, a partition of $T$ with $u$ rows and
largest part $v$ gives a unique defect block with $u$ ones and $v$ zeros,
of length $u+v\le T+1$. Append ones to reach length $n$.

\begin{figure}[ht]
\centering
\includegraphics[width=.9\linewidth]{hooks.pdf}
\caption{The word $110100$ gives the partition $(3,3,2)$. The highlighted
inversion from position 2 to position 5 has distance 3. Its cell has one
cell to the right and one below, so its hook length is 3.}
\end{figure}

Fix $K$ and take $n>K$. Every partition with $T<K$ occurs, and the
sign is $(-1)^T$. For $K\le T\le n/3$, use the bound
$9T^2/(8n^2)$ on $K$ factors in \eqref{eq:hook} and $1/2$ on
the other factors. Their sum is $O_K(n^{-2K})$ by the partition
bound. For $T>n/3$ return to the general orbit bound $2^{-T}$
for $A=1$. These terms, as well as the orbits with $A\ge2$, are
exponentially small. This proves \eqref{eq:hookexp}.
Expanding the finite hook products with $T<5$ gives the terms in
Theorem~\ref{thm:min}. For example the size-one partition contributes
$-1/(n^2-1)$ and the two size-two partitions together contribute
$8/((n^2-1)(n^2-4))$.

\subsection{An exact reciprocal hook sum}
The formula also has an exact infinite version. Recall that an
$n$-core is a partition with no hook length divisible by $n$. The
hook--Vandermonde correspondence for cores is classical in this context,
see Han \cite[Theorem 1.1]{Han} and Dehaye--Han \cite[Theorem 1]{DH}.
We give the direct calculation for our normalization, including even $n$.

\begin{prop}\label{prop:core}
For all $n\ge3$ the following sum converges absolutely and is strictly positive.
\[
 \frac{R_n(\reg)}{\GF}
    =\sum_{\lambda\ {\rm an}\ n\text{-core}}
       \prod_{c\in\lambda}\left(1-\frac{n^2}{h(c)^2}\right)^{-1}.
\]
\end{prop}
\begin{proof}
Number residues from $0$ to $n-1$ here. In each orbit choose the unique
representative with $\sum b_i=0$, possible because one rotation adds
one to the sum and a common translation adds a multiple of $n$.
Write $p_i=i-nb_i$. The positions $p_i-n,p_i-2n,\ldots$ are occupied,
and $p_i,p_i+n,\ldots$ are vacant, for each residue.
Relative to the negative integers the number of additions minus deletions
is zero. Listing occupied positions $\beta_1>\beta_2>\cdots$, we
therefore have $\beta_j=-j$ eventually and
$\lambda_j=\beta_j+j$ is a partition.

For clarity, the vacant positions are $k-1-\lambda'_k$ for $k\ge1$
where $\lambda'$ denotes the conjugate partition. Indeed these positions
increase strictly. They lie below $\beta_j$ exactly when $k\le\lambda_j$,
and there are $\lambda_j-\lambda_{j+1}$ between $\beta_{j+1}$ and
$\beta_j$, filling all gaps. Thus the positive differences between
occupied and vacant positions are precisely
$\lambda_j-k+\lambda'_k-j+1$, the hook lengths with multiplicity.
The absence of hooks divisible by $n$ is equivalent to the occupied
positions being downward closed in each residue class. This reverses the
construction, with $\sum b_i=0$ forced by $\beta_j=-j$ eventually.

Take $i<j$, $s=j-i$, $u=b_i-b_j$, $D=|s+nu|$ and $m=\lfloor D/n\rfloor$.
Between the two residue classes the hooks have lengths $D-an$ with
multiplicity $a$ for $a=1,\ldots,m$. Indeed an occupied position on
the higher runner and a vacant position on the lower one differ by
$D-an$ in exactly $a$ ways. With $r=D-mn$ the product telescopes to
\[
 \prod_{a=1}^{m}\left(1-\frac{n^2}{(D-an)^2}\right)^a
 =(-1)^m\frac{D}{r}\left(\frac{n-r}{r}\right)^m
 =(-1)^m\frac{D}{s}\left(\frac{n-s}{s}\right)^u .
\]
The last equality uses $(m,r)=(u,s)$ for $u\ge0$ and
$(m,r)=(-1-u,n-s)$ otherwise. In the full product the extra powers
$\big((n-s)/s\big)^u$ cancel. For the exponent of each $b_i$ this
is just $\prod_{r=1}^{n-1}(n-r)/r=1$ using forward residues.
The inverse of the remaining factor is exactly the signed ratio of
sincs at distance $D/n$ and $s/n$. Summing once per orbit proves
the formula, and Part~I proves absolute convergence and positivity.
\end{proof}

\barhead{Checks on the expansion}
The included \mname{exact/regular.py} checks ratios by reconstructing
diagrams directly from lifted points. It tests every binary word for
$n=3,\ldots,12$ and $19\,525$ additional anchored labels with entries
in $[-2,2]$. A partition enumeration and a separate word enumeration
give the same series through $n^{-24}$. These are checks on the formulas.
The proof of the high-rank conclusion uses inequalities valid for
arbitrarily large $n$.

\end{document}